\newcommand*{\AuthorName}{Etsuo Kato}
\newcommand*{\Affiliation}{}
\newcommand*{\EmailAddress}{}
\newcommand*{\AcknowledgementsText}{}
\newcommand*{\RevisionDate}{22 December 2026}
\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=27mm,bottom=25mm,headheight=23pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,enumitem,fancyhdr,xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \begingroup
  \def\mapsize#1#2{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapsize{parenleft}{0028}\mapsize{parenright}{0029}
  \mapsize{bracketleft}{005B}\mapsize{bracketright}{005D}
  \mapsize{braceleft}{007B}\mapsize{braceright}{007D}
  \mapsize{radical}{221A}
  \pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{vextendsingle}{007C}
  \endgroup
\fi
\usepackage{amssymb}
\definecolor{ink}{HTML}{162F43}
\definecolor{teal}{HTML}{00635E}
\definecolor{slate}{HTML}{435C6F}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Lie algebras generated by tetration at integer heights: exceptional pairs and the Kneser case},
 pdfsubject={Lie algebras generated by logarithmic derivatives at integer heights},
 pdfkeywords={tetration, Lie algebras, vector fields, Kneser tetration, Abel functions, algebraic independence}]{hyperref}
\usepackage{bookmark}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate}\leaders\hrule height .35pt\hfill}}
\renewcommand{\baselinestretch}{1.12}
\setlist[enumerate]{leftmargin=2.2em,topsep=3pt,itemsep=2pt,parsep=0pt}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.2ex plus -.4ex}{1.2ex}{\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.7ex plus -.4ex}{.7ex}{\sffamily\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{paper}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{teal}}{.}{.55em}%
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{\sffamily(#3)}}}
\theoremstyle{paper}
\newtheorem{main}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newtheorem{counterex}[lemma]{Counterexample}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Span}{span}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\pol}{\R[Z]_{\leq 2}}
\newcommand{\mt}[1]{Theorem~\ref{#1}}
\newcommand{\lm}[1]{Lemma~\ref{#1}}
\newcommand{\prp}[1]{Proposition~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\sffamily doi:\,#1}}}
\newcommand{\term}[1]{\textsf{\textbf{#1}}}
\ifx\AuthorName\empty\else
  \hypersetup{pdfauthor={\AuthorName}}
\fi
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{5pt}
\thispagestyle{plain}
\pdfbookmark[0]{Lie algebras generated by tetration at integer heights: exceptional pairs and the Kneser case}{title}
\begin{center}
{\sffamily\small\color{teal}\RevisionDate\quad\textperiodcentered\quad Preprint v1.0.0\quad\textperiodcentered\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\vspace{7pt}
{\sffamily\bfseries\color{ink}\fontsize{19.5}{23}\selectfont
Lie algebras generated by tetration\\[2pt]at integer heights\par}
\vspace{4pt}
{\sffamily\large\color{teal}Exceptional pairs and the Kneser case\par}
\ifx\AuthorName\empty\else
  \vspace{7pt}{\large\AuthorName\par}
  \ifx\Affiliation\empty\else{\small\Affiliation\par}\fi
  \ifx\EmailAddress\empty\else{\small\href{mailto:\EmailAddress}{\texttt{\EmailAddress}}\par}\fi
\fi
\end{center}
\begin{quote}\small
\noindent\term{Abstract.}
For a smooth interpolation of tetration, the left logarithmic derivative at each positive integer height defines a vector field on the interval of bases. If the height derivative at height one never vanishes, at most one pair of distinct positive integer heights generates a finite-dimensional real Lie algebra. We characterize such pairs by a quadratic identity and realize any prescribed pair in dimension two or three. We prove that the three-dimensional function spaces associated with distinct pairs intersect only at zero. The coefficients relative to the field at height one are algebraically independent over \(\R\) for heights \(n\geq2\).

For Kneser tetration every pair of distinct positive integer heights generates an infinite-dimensional algebra on every open interval of bases above \(e^{1/e}\). We deduce this from a growth criterion for the flow of the first field, using joint real analyticity and bounds on the height derivative from a companion paper. A real-analytic change of height can restore any prescribed exception.
\end{quote}
\noindent{\small\term{Keywords.} Tetration, Lie algebras of vector fields, Abel functions, algebraic independence.\par}
\noindent{\small\term{2020 Mathematics Subject Classification.} Primary 17B66. Secondary 26A18, 30D05, 39B12.\par}

\section{Introduction}
An Abel coordinate for \(z\mapsto x^z\) turns iteration at a fixed base into translation \cite{TK}. We instead fix the height \(t\) and vary the base in \(T_t(x)=K(x,t)\). Differentiating \(T_n^{-1}\circ T_{n+\varepsilon}\) at \(\varepsilon=0\) measures the change of base equivalent to a small change of height. This comparison arose from a question in information geometry. In the Kneser case it relates changes of height to the phase distribution in \cite[\S7]{Bayes}.

Which pairs of these vector fields can generate finite-dimensional Lie algebras? Kirillov and coauthors \cite{KK,KKM} studied growth for generic vector fields on the line. Here the functional equation forces a common factor,
\[
 X_n=v w_n\partial_x,\qquad v(x)=\partial_tK(x,1),\qquad w_1=1.
\]
The integer towers determine all the ratios \(w_j/w_i\), but changing \(v\) can change the dimension. We prove that a pair \(i<j\) is exceptional precisely when \(v^2\) belongs to a space \(\E_{ij}\). Distinct spaces intersect only at zero (\prp{prop:sep}). Algebraic independence already settles the case of three heights, but cannot by itself prove uniqueness of an exceptional pair (Counterexample~\ref{ex:two}).

For the Kneser family we exclude all pairs at once. If \(v>0\) is real analytic on a half-line, an exceptional pair would force the flow time \(\int_x^{x^2}\dd u/v(u)\) either to stay away from zero or to be \(O((\log x)^{-1/2})\). The Kneser flow time lies strictly between these regimes. Sections~\ref{sec:ratios}--\ref{sec:realise} prove the smooth classification. Section~\ref{sec:growth} proves the growth criterion, and Section~\ref{sec:kneser} applies it using \cite[Theorems~D and~E]{Abel}.
\newpage
\section{Setting and main results}
Let \(I\subset(1,\infty)\) be a nonempty open interval and \(\N=\{1,2,\ldots\}\). Write \(\mathcal K(I)\) for the class of real-valued smooth functions \(K\) defined on a neighborhood of \(I\times\N\) such that
\begin{equation}\label{eq:K}
 K(x,1)=x,\qquad K(x,t+1)=x^{K(x,t)},\qquad
 v(x):=\partial_tK(x,1)\ne0\quad(x\in I).
\end{equation}
We require the functional equation near each positive integer height. Prescribing the values at the integers alone would leave the height derivatives undetermined. No group law for the maps \(T_t\) is assumed.

For \(K\in\mathcal K(I)\), define the left logarithmic derivative at height \(n\) by
\begin{equation}\label{eq:field}
 X_n=\left.\frac{\dd}{\dd\varepsilon}\right|_{0}
 (T_n^{-1}\circ T_{n+\varepsilon})(x)\,\partial_x
 =\frac{\partial_tK(x,n)}{T_n'(x)}\,\partial_x .
\end{equation}
The inverse is defined locally near \(T_n(x)\). Section~\ref{sec:ratios} proves \(T_n'>0\), so the chain rule gives the last equality. This is the local version of left logarithmic differentiation \cite[\S5.1]{KM}.

For \(i<j\) write \(\g_{ij}=\Lie_{\R}\langle X_i,X_j\rangle\) and \(d_{ij}=\dim_{\R}\g_{ij}\).
We use the usual bracket \([f\partial_x,g\partial_x]=(fg'-gf')\partial_x\) and take only real linear combinations and finite iterated brackets. A pair is \emph{exceptional} if \(d_{ij}<\infty\).

\begin{main}[Uniqueness of the exceptional pair]\label{thm:one}
For each \(K\in\mathcal K(I)\),
\[
 \#\{(i,j)\in\N^2:i<j,\ d_{ij}<\infty\}\leq1 .
\]
\end{main}
To state the criterion, put \(L=\log x\). The recursion \(T_1=x,\ T_{n+1}=x^{T_n}\) defines each integer tower on all of \((1,\infty)\). With the empty product equal to one, set
\begin{equation}\label{eq:weights}
 a_0=1,\quad a_n=\frac{1}{L^n\prod_{r=1}^{n-1}T_r}\ (n\geq1),\quad
 S_n=\sum_{r=0}^{n-1}a_r,\quad w_n=\frac1{S_n},\quad z_{ij}=1-\frac{w_j}{w_i}.
\end{equation}
\begin{main}[Quadratic criterion]\label{thm:test}
The pair \(i<j\) is exceptional if and only if some real polynomial \(P\) of degree at most two satisfies
\begin{equation}\label{eq:test}
 v^2 w_i^2(z_{ij}')^2=P(z_{ij})\qquad\text{on }I.
\end{equation}
Such a polynomial is unique. The dimension is two if \(P\) is the square of a real affine polynomial, including a constant, and three otherwise.
\end{main}
\begin{main}[Classification and realization]\label{thm:all}
The array \((d_{ij})_{i<j}\) has exactly one of the following forms.
\begin{enumerate}[label=(\roman*)]
\item Every entry is infinite.
\item One entry is two and every other entry is infinite.
\item One entry is three and every other entry is infinite.
\end{enumerate}
All three patterns occur on every \(I\). The location of the finite entry in (ii) and (iii) can be prescribed. Each pattern admits a realization with \(\partial_tK>0\) on \(I\times(-1,\infty)\).
\end{main}
\newpage
\section{Integer heights and asymptotic scales}\label{sec:ratios}
Set \(B_n=T_n'\) and \(H_n=\partial_tK(x,n)\). Differentiating \eqref{eq:K} in the base and the height gives
\begin{equation}\label{eq:diff}
 B_{n+1}=T_{n+1}\left(LB_n+\frac{T_n}{x}\right),\qquad
 H_{n+1}=LT_{n+1}H_n .
\end{equation}
For the first recurrence, Pow \cite[p.~3]{Pow} differentiates \(LT_n\) in \(x\) to obtain \(LB_n+T_n/x\). For the second, differentiation in height keeps \(L\) fixed. Since \(B_1=1\) and \(L>0\), induction gives \(B_n>0\). Both recurrences also appear in Ueda's withdrawn preprint \cite[\S6, p.~17]{Ueda}.

Put \(D_n=H_n/v\). Since \(D_1=1\) and \(D_{n+1}=LT_{n+1}D_n\), we obtain
\[
 D_n=\frac{L^{n-1}}{x}\prod_{r=1}^n T_r,\qquad
 \frac{B_{n+1}}{D_{n+1}}-\frac{B_n}{D_n}=\frac{T_n}{xLD_n}=a_n .
\]
Summing from \(B_1/D_1=1=a_0\) gives
\begin{equation}\label{eq:factor}
 B_n/D_n=S_n,\qquad X_n=vw_n\partial_x .
\end{equation}
Setting \(T_0:=1\) in the product below, we recover Pow's formula for the base derivative \cite[\S3.2, pp.~3--4]{Pow} by expanding \(D_n S_n\).
\[
 B_n=\sum_{j=0}^{n-1}D_n a_j
     =\frac1x\sum_{j=0}^{n-1} L^{n-1-j}\prod_{r=j}^{n}T_r .
\]
By \eqref{eq:factor}, \(X_n\) depends on the interpolation only through \(v\). The weights \(w_n\) depend only on the integer towers and are positive and real analytic on \((1,\infty)\).

\begin{lemma}[Monotonicity]\label{lem:mono}
For \(i<j\) one has \(0<z_{ij}<1\) and \(z_{ij}'<0\) on \((1,\infty)\).
\end{lemma}
\begin{proof}
The range follows from \(S_j>S_i>0\). Write
\[
 \frac{S_j}{S_i}=1+\sum_{r=i}^{j-1}\frac{a_r}{S_i},
 \qquad \frac{S_i}{a_r}=\sum_{m=0}^{i-1}\frac{a_m}{a_r}.
\]
For \(0\leq m<i\leq r\) we have \(a_m/a_r=L^{r-m}\prod_{s=\max(1,m)}^{r-1}T_s\).
Each factor is positive with positive derivative. Thus \((S_i/a_r)'>0\), so \((S_j/S_i)'<0\). Now use \(z_{ij}=1-S_i/S_j\).
\end{proof}
\begin{lemma}[Separation of scales]\label{lem:decay}
Fix the indices and let \(x\to\infty\). For every \(M\in\N\),
\begin{align}
 a_j&=o(a_i^M),\qquad z_{ij}\sim a_i &&(i<j),\label{eq:decay}\\
 0<z_{ik}-z_{ij}&\sim a_j,\qquad z_{ik}-z_{ij}=o(z_{ij}^{M}) &&(i<j<k).\label{eq:flat}
\end{align}
Here \(f\sim g\) means \(f/g\to1\).
\end{lemma}
\begin{proof}
First \(a_2/a_1^M=L^{M-2}e^{-L}\to0\). For \(n\geq2\), the towers increase with height since \(T_2>T_1\) and \(s\mapsto x^s\) is increasing. For large \(x\) this gives
\[
 \frac{a_{n+1}}{a_n^M}
 =\frac{(1/a_n)^{M-1}}{LT_n}
 \leq\frac{(LT_{n-1})^{n(M-1)}}{L\exp(LT_{n-1})}\longrightarrow0 .
\]
This proves the first estimate for all \(i<j\). Since \(S_n\to1\) and \(a_{r+1}=o(a_r)\),
\[
 z_{ij}=\frac{\sum_{r=i}^{j-1}a_r}{S_j}\sim a_i,\qquad
 z_{ik}-z_{ij}=\frac{S_i}{S_jS_k}\sum_{r=j}^{k-1}a_r\sim a_j .
\]
Together these imply \eqref{eq:flat}.
\end{proof}
\newpage
\section{Algebraic independence at integer heights}\label{sec:indep}
The constant coefficient \(w_1=1\) is the only one we need to exclude. The difference between consecutive coefficients gives a convenient set of variables for the proof.

\begin{prop}[Algebraic independence]\label{prop:indep}
For every \(N\geq2\), the functions \(w_2,\ldots,w_N\) are algebraically independent over \(\R\) on every nonempty open subinterval of \(I\), including \(I\) itself. In the fraction field of the ring of real analytic functions on \(I\),
\begin{equation}\label{eq:trdeg}
 \trdeg_{\R}\R(w_2,\ldots,w_N)=N-1,\qquad
 \trdeg_{\R}\R(w_2,w_3,\ldots)=\aleph_0 .
\end{equation}
\end{prop}
\begin{proof}
A polynomial relation on any such subinterval extends to \((1,\infty)\) by real analyticity. Consider the successive differences
\[
 b_n=w_n-w_{n+1}=\frac{a_n}{S_n S_{n+1}}\sim a_n\qquad (1\leq n<N).
\]
By \lm{lem:decay}, each \(b_n\) tends to zero and \(b_{n+1}=o(b_n^M)\) for every positive integer \(M\) whenever both terms are defined. For all sufficiently large \(x\),
\(1>b_1>\cdots>b_{N-1}>0\).

For a nonnegative integer vector \(\alpha\) write \(b^\alpha=\prod_{n=1}^{N-1}b_n^{\alpha_n}\).
Given distinct \(\alpha,\beta\), take the largest index \(r\) for which \(\alpha_r\ne\beta_r\) and interchange them if needed so that \(\alpha_r>\beta_r\).
If \(r=1\), then \(b^\alpha/b^\beta=b_1^{\alpha_1-\beta_1}\to0\).
Otherwise set \(N_-=\sum_{n<r}\max(\beta_n-\alpha_n,0)\). We obtain
\begin{equation}\label{eq:dom}
 0<\frac{b^\alpha}{b^\beta}
 =b_r^{\alpha_r-\beta_r}\prod_{n<r} b_n^{\alpha_n-\beta_n}
 \leq\frac{b_r}{b_{r-1}^{N_-}}\longrightarrow0 .
\end{equation}
Indeed \(b_r^{\alpha_r-\beta_r}\leq b_r\) because \(b_r<1\). For \(n<r\) we have \(b_{r-1}\leq b_n<1\), so discarding the factors with positive exponents bounds the product by \(b_{r-1}^{-N_-}\). When \(N_-=0\), the limit follows from \(b_r\to0\).

Thus every finite collection of distinct monomials has a unique dominant term. In a putative nonzero polynomial relation, divide by that monomial and let \(x\to\infty\). Its coefficient would have to vanish. This proves algebraic independence of the \(b_n\).
The affine change \(w_n=1-\sum_{r=1}^{n-1}b_r\) is invertible, so the result transfers to the \(w_n\). Every polynomial uses finitely many variables, which also proves the countable assertion.
\end{proof}

\begin{cor}[Ratios for three heights]\label{cor:three}
For \(i<j<k\), the functions \(F=w_j/w_i\) and \(G=w_k/w_i\) are algebraically independent over \(\R\). The fields \(X_i,X_j,X_k\) generate an infinite-dimensional real Lie algebra.
\end{cor}
\begin{proof}
If \(i=1\), apply \prp{prop:indep} directly. Otherwise, multiply a relation of total degree \(d\) by \(w_i^d\). The terms \(F^pG^q\) give distinct monomials \(w_i^{d-p-q}w_j^pw_k^q\), contradicting the same proposition.

If the algebra were finite dimensional, the nonvanishing of \(X_i\) and Lie's local classification \cite[\S3, Theorem~3, p.~602]{ES} would give a local coordinate in which the three coefficients are polynomials \(A,B,C\) of degree at most two. The six products \(A^2,AB,AC,B^2,BC,C^2\) lie in a five-dimensional polynomial space. Divide a nontrivial linear dependence by \(A^2\). Since ratios are unchanged by the coordinate transformation, this gives a polynomial relation between \(F=B/A\) and \(G=C/A\) on an open subinterval, a contradiction.
\end{proof}
\newpage
\section{Finite-dimensional Lie algebras generated by two fields}\label{sec:criterion}
\subsection{A criterion in terms of the coefficient ratio}
Write the second field as \(fX\), with \(X\) nowhere zero. We write \(Xf\) for the derivative of \(f\) along \(X\) and \(\pol\) for the real polynomials of degree at most two. The next criterion expresses the local classification in terms of \(f\) alone once \(X\) is fixed.

\begin{prop}[Quadratic first integral]\label{prop:criterion}
Let \(X\) be a smooth vector field and \(f\) a smooth real function on a connected open interval. Suppose that \(X\) and \(Xf\) are nowhere zero. Then
\[
 \dim_{\R}\Lie_{\R}\langle X,fX\rangle<\infty
 \quad\Longleftrightarrow\quad
 (Xf)^2=P(f)\ \text{for some } P\in\pol .
\]
The polynomial is unique. The dimension is two when \(P\) is a square in \(\R[Z]\) and three otherwise.
\end{prop}
\begin{proof}
Assume finite dimensionality. Near any point, the local classification of smooth vector fields on the line \cite[\S3, Theorem~3, p.~602]{ES} gives a coordinate \(u\) in which
\[
 X=A(u)\partial_u,\qquad fX=B(u)\partial_u,\qquad
 \deg A,\deg B\leq2 .
\]
No analyticity in the original coordinate is required. Appendix~\ref{sec:append} gives a direct proof of necessity without invoking the classification.

Introduce an independent parameter \(Z\) and write
\[
 Q_Z(u)=B(u)-ZA(u)=\alpha(Z)u^2+\beta(Z)u+\gamma(Z).
\]
The coefficients are affine in \(Z\), so \(P(Z)=\beta(Z)^2-4\alpha(Z)\gamma(Z)\) has degree at most two. The identity
\[
 (\partial_u Q_Z)^2-4\alpha(Z)Q_Z=P(Z)
\]
holds even if the leading coefficient vanishes. Substitute \(Z=f(u)=B(u)/A(u)\) after differentiating in \(u\). Since \(Q_{f(u)}(u)=0\),
\[
 P(f)=(B'-fA')^2=(Af')^2=(Xf)^2 .
\]
On every open subinterval \(f\) has an interval of values with nonempty interior because \(Xf\ne0\). Hence the local polynomials agree on overlaps and give a unique polynomial on the connected interval.

Conversely, let \(g=Xf\) and \(g^2=af^2+bf+c\). Differentiation gives \(Xg=af+b/2\) since \(g\ne0\). For \(E_0=X,\ E_1=fX,\ E_2=gX\),
\begin{equation}\label{eq:bracket}
 [E_0,E_1]=E_2,\quad [E_0,E_2]=aE_1+\tfrac b2 E_0,\quad
 [E_1,E_2]=-\tfrac b2 E_1-cE_0 .
\end{equation}
Their real span is therefore the generated algebra. As \(1,f\) are linearly independent, the dimension is two precisely when \(g=\lambda f+\mu\). Equivalently, \(P(Z)=(\lambda Z+\mu)^2\). For the reverse implication, the continuous quotient \(g/(\lambda f+\mu)\) takes values in \(\{-1,1\}\) and is constant.
\end{proof}

\begin{proof}[Proof of \mt{thm:test}]
Since \(X_i-X_j=z_{ij}X_i\), we have
\(\g_{ij}=\Lie_{\R}\langle X_i,z_{ij}X_i\rangle\).
By \lm{lem:mono} and \eqref{eq:factor}, \(X_i z_{ij}=v w_i z_{ij}'\ne0\). Apply \prp{prop:criterion} with \(X=X_i\) and \(f=z_{ij}\).
\end{proof}
\newpage
\subsection{Why algebraic independence does not imply uniqueness}
The infinite-dimensionality assertion of Corollary~\ref{cor:three} also follows from \mt{thm:one}. Indeed, any triple then contains at least two pairs that generate infinite-dimensional algebras. The proof in Section~\ref{sec:indep} uses only algebraic independence and the local classification.

\begin{counterex}[Two distinct affine subalgebras]\label{ex:two}
On \(I\subset(1,\infty)\) put
\[
 X=\partial_x,\qquad Y=x\partial_x,\qquad W=e^x\partial_x .
\]
The two coefficient ratios \(x,e^x\) relative to \(X\) are algebraically independent over \(\R\).
Yet, writing \(d(U,V)=\dim_{\R}\Lie_{\R}\langle U,V\rangle\), we have
\[
 d(X,Y)=d(X,W)=2,\qquad d(Y,W)=\infty .
\]
In particular, the triple generates an infinite-dimensional algebra.
\end{counterex}
\begin{proof}
Suppose \(\sum_{k=0}^m p_k(x)e^{kx}=0\) on \(I\), with \(p_k\in\R[x]\) and \(p_m\ne0\).
The identity extends to the whole real line by real analyticity. Dividing by \(e^{mx}\) and letting \(x\to\infty\) gives \(p_m(x)\to0\), impossible for a nonzero polynomial.

Since \([X,Y]=X\) and \([X,W]=W\), both pairs span copies of the two-dimensional Lie algebra of the affine group of the line. These are distinct subalgebras of the vector fields on \(I\) because \(e^x\) is not affine in \(x\).

For the remaining pair, direct computation gives
\[
 [Y,R(x)e^x\partial_x]=\bigl(xR'(x)+(x-1)R(x)\bigr)e^x\partial_x .
\]
Set \(R_0=1\) and \(R_{n+1}=xR_n'+(x-1)R_n\). Then
\[
 (\ad Y)^n W=R_n(x)e^x\partial_x,\qquad \deg R_n=n .
\]
Only \(xR_n\) raises the degree. Thus these iterated brackets are linearly independent over \(\R\), proving the claim.
\end{proof}

\noindent\term{The common multipliers.}
Multiply the three fields by a nowhere-zero smooth function \(h\). Applying \prp{prop:criterion} to the two ratios yields
\begin{align*}
 d(hX,hY)<\infty &\quad\Longleftrightarrow\quad
 h^2\in V_1=\Span_{\R}\{1,x,x^2\},\\
 d(hX,hW)<\infty &\quad\Longleftrightarrow\quad
 h^2\in V_2=\Span_{\R}\{1,e^{-x},e^{-2x}\}.
\end{align*}
For \(h=1\), the identities \((X(x))^2=1\) and \((X(e^x))^2=e^{2x}\) give \(P_1(Z)=1\) and \(P_2(Z)=Z^2\), respectively. Both spaces therefore contain all constants.

Conversely, the two representations of a common element agree on \((1,\infty)\) by real analyticity. The first is a polynomial. The second has a finite limit at infinity, so the common element must be constant. Hence
\[
 V_1\cap V_2=\R\cdot1 .
\]
Since \(I\) is connected, both pairs generate finite-dimensional algebras if and only if \(h\) is a nonzero constant.

For tetration, all \(z_{ij}\) tend to zero. For different lower heights, one decays faster than every power of the other. For equal lower heights, their difference does so. Section~\ref{sec:separation} uses these estimates to exclude every nonzero common element.
\newpage
\section{Separation of the function spaces}\label{sec:separation}
For each \(i<j\), define a real vector space of analytic functions on \(I\) by
\begin{equation}\label{eq:spaces}
 \E_{ij}(I)=
 \left\{\left.\frac{P(z_{ij})}{w_i^2(z_{ij}')^2}\right|_I :
          P\in\pol\right\}.
\end{equation}
By \lm{lem:mono}, the map from \(P\) to the displayed function is injective. Thus
\(\dim_{\R}\E_{ij}(I)=3\). Theorem~\ref{thm:test} can now be written as
\[
 d_{ij}<\infty\quad\Longleftrightarrow\quad v^2\in\E_{ij}(I).
\]
It remains to determine whether two such spaces can contain the same square. In fact we can exclude every nonzero common element, regardless of its sign.

\begin{prop}[Separation]\label{prop:sep}
If \(i<j\), \(k<\ell\) and \((i,j)\ne(k,\ell)\), then
\[
 \E_{ij}(I)\cap\E_{k\ell}(I)=\{0\}.
\]
\end{prop}
\begin{proof}
Suppose a nonzero common element exists. Abbreviate \(z=z_{ij}\) and \(y=z_{k\ell}\). For some nonzero \(P,Q\in\pol\) we have
\begin{equation}\label{eq:intersect}
 \frac{P(z)}{w_i^2(z')^2}=\frac{Q(y)}{w_k^2(y')^2}
\end{equation}
on \(I\). The denominators never vanish on \((1,\infty)\), and both sides are real analytic there. Thus the identity extends to all \(x>1\), even when \(I\) is bounded. This step does not require an extension of \(K\) or \(v\).

Both \(z\) and \(y\) decrease to zero through positive values. Choose signs so that \(A=\pm P\) and \(B=\pm Q\) are positive on a sufficiently small interval to the right of zero. Taking absolute values in \eqref{eq:intersect} gives, for all sufficiently large \(x\),
\begin{equation}\label{eq:speed}
 \frac{w_i|z'|}{\sqrt{A(z)}}=\frac{w_k|y'|}{\sqrt{B(y)}}=:F(x)>0 .
\end{equation}

\medskip\noindent\term{Case 1. The lower heights differ.}
We can assume \(i<k\). By \lm{lem:decay},
\begin{equation}\label{eq:fast}
 y=o(z^M)\qquad\text{for every }M\in\N .
\end{equation}
Write \(A(t)\sim c t^m\) as \(t\downarrow0\), with \(c>0\) and \(m\in\{0,1,2\}\).
Since \(w_i\to1\), we have \(F\sim c^{-1/2}|z'|z^{-m/2}\). Choose \(x_0\) so that \eqref{eq:speed} holds for \(x\geq x_0\). Substituting \(t=z(r)\) gives
\begin{align}
 \int_x^\infty F(r)\,\dd r
 &\sim\frac{z(x)^{1-m/2}}{\sqrt{c}\,(1-m/2)}
 &&(m=0,1),\label{eq:finite}\\
 \int_{x_0}^x F(r)\,\dd r
 &\sim\frac1{\sqrt c}\log\frac{1}{z(x)}
 &&(m=2).\label{eq:infinite}
\end{align}
Indeed, the ratio of the positive integrands lies between \(1-\varepsilon\) and \(1+\varepsilon\) on a sufficiently late tail. For \(m=2\) the integral over the initial bounded segment is negligible compared with the diverging logarithm.

\newpage
Apply the same estimates to the other representation of \(F\), with \(B(t)\sim d t^n\), \(d>0\), and \(y\) in place of \(z\). If exactly one of \(m,n\) equals two, the same integral over \([x_0,\infty)\) would both converge and diverge. If both are less than two, \eqref{eq:finite} yields
\[
 y\sim C z^\alpha,\qquad
 \alpha=\frac{1-m/2}{1-n/2}\in\{1/2,1,2\},\qquad C>0 ,
\]
contrary to \eqref{eq:fast}. If both equal two, \eqref{eq:infinite} gives
\(\log(1/y)/\log(1/z)\to\sqrt{d/c}\).
But for any \(M\in\N\) we eventually have \(y<z^M\), so this ratio tends to infinity. This exhausts the possibilities in Case 1.

\medskip\noindent\term{Case 2. The lower heights coincide.}
Assume \(i=k\) and \(j<\ell\). The weights \(w_i,w_k\) cancel in \eqref{eq:speed}. By \eqref{eq:flat}, \(y-z>0\) and \(y-z=o(z^M)\) for every positive integer \(M\).
Use \(u=z(x)\) as a coordinate near infinity and write \(y(x)=Y(u)\). Both \(z'\) and \(y'\) are negative by \lm{lem:mono}. Thus, for all sufficiently small \(u>0\),
\begin{equation}\label{eq:Y}
 Y'(u)=\sqrt{\frac{B(Y(u))}{A(u)}},\qquad
 0<Y(u)-u=o(u^M)\quad(M\in\N).
\end{equation}
To compare the two polynomials at the same argument, introduce
\[
 \Delta(u)=\int_u^{Y(u)}\frac{\dd t}{\sqrt{B(t)}} .
\]
Since \(B\) has order at most two at zero, \(1/\sqrt{B(t)}\leq C/t\) for small positive \(t\). Applying \eqref{eq:Y} with exponent \(M+1\) gives
\begin{equation}\label{eq:Hsmall}
 0<\Delta(u)\leq C\frac{Y(u)-u}{u}=o(u^M)\qquad(M\in\N).
\end{equation}
Differentiating at both endpoints and using the differential equation in \eqref{eq:Y} yields
\begin{equation}\label{eq:Hprime}
 \Delta'(u)=\frac{1}{\sqrt{A(u)}}-\frac{1}{\sqrt{B(u)}}
 =\frac{B(u)-A(u)}
 {\sqrt{A(u)B(u)}\bigl(\sqrt{A(u)}+\sqrt{B(u)}\bigr)} .
\end{equation}
If \(A\ne B\), then \(B-A\) is a nonzero polynomial of degree at most two. Near zero on the right it has constant sign and \(|B(u)-A(u)|\geq c_1 u^2\) for some \(c_1>0\). The denominator is positive and bounded above. Hence \(\Delta'\) has constant sign and \(|\Delta'(u)|\geq c_2u^2\) for some \(c_2>0\).
Integrating over \([\eta,u]\) and letting \(\eta\downarrow0\) gives \(|\Delta(u)|\geq c_2u^3/3\), contradicting \eqref{eq:Hsmall} with \(M=3\).
If \(A=B\), then \(\Delta\) is constant by \eqref{eq:Hprime}, which is incompatible with \(\Delta>0\) and \(\Delta(u)\to0\). This proves separation.
\end{proof}

\begin{proof}[Proof of \mt{thm:one}]
Two exceptional pairs would place the same nonzero function \(v^2\) in both spaces by \mt{thm:test}, contrary to \prp{prop:sep}.
\end{proof}
\noindent\term{Scope of separation.}
The argument covers pairs that share a height and pairs that are disjoint. Pairwise trivial intersections alone do not imply that the sum of three or more spaces is direct.
\newpage
\section{Realizing every dimension pattern}\label{sec:realise}
To prove \mt{thm:all} we must realize the required common factors by actual interpolations. Positive smooth functions suffice, even on an unbounded interval.

\begin{lemma}[Prescribing the height derivative]\label{lem:exist}
For every positive \(v\in C^\infty(I)\) there is a smooth \(K\) on \(I\times(-1,\infty)\) satisfying \eqref{eq:K} with the prescribed \(v\), with the functional equation valid throughout this domain and with \(\partial_tK>0\) everywhere.
\end{lemma}
\begin{proof}
Put \(p=v/(xL^2)\) and \(\delta=e^{-pL}/(4(1+p))\), both functions of \(x\). Then \(p>0\) and \(0<\delta<1/4\). Choose a smooth nondecreasing function \(\chi:\R\to[0,1]\) equal to zero for \(s\leq1\) and one for \(s\geq2\). For \(0\leq r\leq1\) set
\begin{equation}\label{eq:seed}
 h(x,r)=(1-\chi(r/\delta))\,p r+\chi(r/\delta)\,x^{p(r-1)} .
\end{equation}
On the transition interval \(\delta\leq r\leq2\delta\),
\[
 pr\leq 2p\delta < e^{-pL}\leq x^{p(r-1)} .
\]
Consequently the term containing \(\chi'\) in \(\partial_r h\) is nonnegative. The other terms form a convex combination of two positive derivatives. Thus \(\partial_r h>0\) on the entire interval.

Define \(K(x,t)=h(x,t+1)\) for \(-1\leq t\leq0\) and extend to \(t\geq0\) by the functional equation. Since \(h(x,0)=0\) and \(h(x,1)=1\), the values agree at zero. Just to the left of zero, \eqref{eq:seed} gives \(K(x,t)=x^{pt}\). Just to the right, \(K(x,t)=x^{h(x,t)}=x^{pt}\).
Near any \(x_0\in I\), continuity gives a positive lower bound for \(\delta\), so these formulas agree on a two-variable neighborhood of \((x_0,0)\). This also matches all mixed derivatives. Subsequent joins are smooth by composition, which preserves positivity of the height derivative since \(L>0\). Finally
\[
 K(x,1)=x,\qquad
 \partial_tK(x,1)=xL\,\partial_tK(x,0)=xL^2p=v .
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of \mt{thm:all}]
Theorems~\ref{thm:one} and~\ref{thm:test} leave only the three listed patterns. Fix a pair \(i<j\) and put \(z=z_{ij}\). By \lm{lem:mono}, both functions
\[
 v_2=\frac{1}{w_i|z'|},\qquad
 v_3=\frac{\sqrt{1+z^2}}{w_i|z'|}
\]
are positive and real analytic. Realize them using \lm{lem:exist}. Their respective polynomials in \eqref{eq:test} are \(1\) and \(1+Z^2\). Only the former is a square. This realizes (ii) and (iii), with all other pairs infinite dimensional by \mt{thm:one}. In the first case \(u=w_j/w_i=1-z\) gives \(X_i=\partial_u\) and \(X_j=u\partial_u\). The key fact here is \(u'>0\), which is stronger than strict monotonicity.

For (i), choose \(x_0\in I\) and take \(v(x)=1+\rho(x-x_0)\), where \(\rho(s)=e^{-1/s^2}\) for \(s>0\) and \(\rho(s)=0\) otherwise. The square \(v^2\) is smooth but fails to be analytic at \(x_0\), since it is one on the left and strictly larger on the right. Every element of each \(\E_{ij}(I)\) is analytic. Hence the interpolation supplied by \lm{lem:exist} has no exceptional pair.
\end{proof}
\newpage
\section{A growth criterion for the absence of exceptional pairs}\label{sec:growth}
The quadratic criterion tests one pair at a time. We now give a single sufficient condition that excludes them all. Let \(b_0\geq1\), \(U=(b_0,\infty)\) and \(K\in\mathcal K(U)\). Assume that \(v>0\) is real analytic on \(U\). Define
\begin{equation}\label{eq:J}
 J(x)=\int_x^{x^2}\frac{\dd u}{v(u)} .
\end{equation}
This is the time taken by the flow of \(X_1\) to move from \(x\) to \(x^2\). The upper endpoint doubles the logarithm of the base.
\begin{main}[Growth criterion]\label{thm:growth}
If
\[
 J(x)\longrightarrow0,\qquad \sqrt{\log x}\,J(x)\longrightarrow\infty,
\]
then no pair is exceptional on any nonempty open interval \(I\subset U\).
\end{main}
\begin{proof}
Suppose \(i<j\) is exceptional on \(I\). By \mt{thm:test}, writing \(z=z_{ij}\), we have \(v^2w_i^2(z')^2=P(z)\) on \(I\) for a nonzero \(P\in\pol\). Real analyticity extends this identity to \(U\). In particular \(P\) is positive just to the right of zero, so \(P(s)\sim d s^m\) as \(s\downarrow0\) for \(d>0\) and \(m\in\{0,1,2\}\).

By \lm{lem:decay}, \(z\sim a_i\). Since every tower increases with the base, \(a_i(x^2)\leq2^{-i}a_i(x)\). Hence
\begin{equation}\label{eq:scaleJ}
 z(x)=O(L^{-1}),\qquad
 \limsup_{x\to\infty}\frac{z(x^2)}{z(x)}\leq2^{-i}\leq\frac12 .
\end{equation}
Use \(s=z(u)\), which decreases by \lm{lem:mono}. Since \(w_i\to1\),
\[
 J(x)=\int_{z(x^2)}^{z(x)}\frac{w_i(z^{-1}(s))}{\sqrt{P(s)}}\,\dd s
 \sim\frac1{\sqrt d}\int_{z(x^2)}^{z(x)}s^{-m/2}\,\dd s .
\]
The relative error is uniform since the upper endpoint tends to zero. For \(m=0,1\) this gives \(J(x)=O(\sqrt{z(x)})=O(L^{-1/2})\). For \(m=2\), \eqref{eq:scaleJ} gives
\[
 \liminf_{x\to\infty}\int_{z(x^2)}^{z(x)}\frac{\dd s}{s}
 =\liminf_{x\to\infty}\log\frac{z(x)}{z(x^2)}\geq\log 2,
 \qquad
 \liminf_{x\to\infty}J(x)\geq\frac{\log 2}{\sqrt d}.
\]
The last bound is attained for \(i=1\), since \(z(x)\sim 1/L\). For \(i\ge2\), \(a_i(x^2)/a_i(x)\leq 2^{-i}/x\) from the factor \(T_1\), so \(J(x)\to\infty\) in this case. Each alternative contradicts a hypothesis.
\end{proof}

\begin{cor}\label{cor:sandwich}
Under the hypotheses on \(U,K,v\) above, if \(xL=o(v(x))\) and \(v(x)=o(xL^{3/2})\), then every pair is infinite dimensional on every open subinterval of \(U\).
\end{cor}
\begin{proof}
The first estimate gives \(J(x)=o(1)\) since \(\int_x^{x^2}\dd u/(u\log u)=\log 2\). The second gives \(\sqrt L\,J(x)\to\infty\) by comparison with \(\int_x^{x^2}\dd u/(u(\log u)^{3/2})=(2-\sqrt2)L^{-1/2}\). Apply \mt{thm:growth}.
\end{proof}
\noindent\term{The two boundary cases.}
Both regimes occur for \((1,2)\). Here \(w_1=1\) and \(z_{12}=1/(1+L)\). In \eqref{eq:test} the choices \(P(Z)=Z\) and \(P(Z)=Z^2\) give, respectively,
\[
\begin{array}{ll}
 v=x(1+L)^{3/2}, & J(x)\sim(2-\sqrt2)L^{-1/2},\\
 v=x(1+L), & J(x)\longrightarrow\log2 .
\end{array}
\]
Both factors are realized by \lm{lem:exist}. Thus replacing the second limit by a positive lower bound, or dropping the first limit, would admit an exceptional pair.
\newpage
\section{Kneser tetration}\label{sec:kneser}
Put \(\eta=e^{1/e}\) and \(U=(\eta,\infty)\). We use Kneser's construction for the base \(e\) \cite{Kneser} and its extension to \(x\in U\) described in \cite[\S4]{TK}. For each such \(x\), take the Kneser Abel function associated with the upper fixed point of the principal logarithm to base \(x\), with the normalization of \cite[Theorem~C and \S7.2]{Abel}. Thus
\[
 A_x:\R\longrightarrow(-2,\infty),\qquad
 A_x(1)=0,\qquad A_x(x^u)=A_x(u)+1 .
\]
The real inverse \(K(x,t)=A_x^{-1}(t)\) satisfies \(K(x,0)=1\), \(K(x,1)=x\) and the functional equation in \eqref{eq:K} for \(t>-2\).

\begin{main}[No exceptional pairs for Kneser tetration]\label{thm:kneser}
For every nonempty open interval \(I\subset U\) and all positive integers \(i<j\),
\[
 \dim_{\R}\Lie_{\R}\langle X_i|_I,X_j|_I\rangle=\infty .
\]
\end{main}

\noindent\term{The two derivative conventions.}
In this paper \(T_t(x)=K(x,t)\) has fixed height. In the companion paper \cite{Abel} the subscript is the base. Writing its function as \(\mathcal T_b(t)=A_b^{-1}(t)\), we have
\[
 \underbrace{\mathcal T_x'(1)}_{\text{height derivative}}
 =\partial_t K(x,1)=v(x),\qquad
 \underbrace{T_1'(x)}_{\text{base derivative}}
 =\partial_x K(x,1)=1 .
\]

\begin{proof}[Proof of \mt{thm:kneser}]
By \cite[Theorem~D]{Abel}, \(K\) is jointly real analytic on \(U\times(-2,\infty)\) and \(\partial_tK>0\). Thus \(K\in\mathcal K(U)\) and \(v\) is positive and real analytic throughout \(U\).

By \cite[Theorem~E, eq.~(1.7)]{Abel}, with \(b=x\) and \(\lambda=L=\log x\), we have
\begin{equation}\label{eq:growth}
 xL\log L\ \lesssim\ v(x)\ \lesssim\ xL(\log L)^3\qquad (x\to\infty).
\end{equation}
Here \(F\lesssim G\) means \(F\leq C G\) for all sufficiently large \(x\), with \(C>0\) independent of \(x\). For \(x\leq u\leq x^2\) we have \(\log L\leq\log\log u\leq\log L+\log 2\). Taking reciprocals in \eqref{eq:growth} and integrating as in \eqref{eq:J} therefore gives
\[
 \frac{1}{(\log L)^3}\ \lesssim\ J(x)\ \lesssim\ \frac{1}{\log L},
 \qquad \int_x^{x^2}\frac{\dd u}{u\log u}=\log 2 .
\]
The upper bound yields \(J(x)\to0\). The lower bound gives \(\sqrt L\,J(x)\to\infty\), since \((\log L)^3=o(\sqrt L)\). Now apply \mt{thm:growth} with \(b_0=\eta\).
\end{proof}

\noindent\term{A probabilistic interpretation.}
Let \(g_x\) be the density of the phase representative in \([0,1)\) for base \(x\), with \(g_x(1)\) defined by its left limit. By \cite[Theorem~7.6 and eq.~(7.6)]{Bayes},
\[
  g_x(1)=A_x'(1)=k_x,\qquad v(x)=\frac{x\log x}{g_x(1)} .
\]
Here \(k_x\) denotes \(k_b\) in \cite[Theorem~E]{Abel} at \(b=x\). Thus the flow time in \eqref{eq:J} is the integral of \(g_u(1)\) against \(\dd u/(u\log u)\) from \(x\) to \(x^2\). The proof above uses only the analytic estimates.
\newpage
\section{Consequences and open questions}\label{sec:remarks}
\subsection{How many heights are needed?}
For Kneser tetration any two distinct positive integer heights suffice. In the full smooth class the order of the quantifiers matters.
\begin{cor}\label{cor:min}
On every \(I\), three heights are necessary and sufficient to guarantee infinite dimension uniformly over \(\mathcal K(I)\). For each fixed \(K\), the minimum is two. Among any \(N\geq2\) heights at least \(\binom N2-1\) pairs generate infinite-dimensional algebras, and this bound is sharp.
\end{cor}
\begin{proof}
By \mt{thm:one} at most one pair is exceptional, and \mt{thm:all} realizes any such pair. A single field generates a one-dimensional algebra.
\end{proof}

\subsection{Examples at heights one, two and three}
For \((1,2)\), \(w_1=1\), \(w_2=L/(1+L)\) and \(z_{12}=1/(1+L)\). Thus
\[
 \E_{12}(I)=\left\{\left.x^2(1+L)^4P\left(\frac{1}{1+L}\right)\right|_I:P\in\pol\right\}.
\]
Two choices of \(v\) making \((1,2)\) the unique exception are shown below.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lccc@{}}
\toprule
\term{Height derivative \(v(x)\)} & \term{Polynomial \(P(Z)\)} & \(d_{12}\) & \term{All other pairs}\\
\midrule
\(x(1+L)^2\) & \(1\) & \(2\) & \(\infty\)\\
\(x(1+L)\sqrt{(1+L)^2+1}\) & \(1+Z^2\) & \(3\) & \(\infty\)\\
\bottomrule
\end{tabular}
\end{center}
For \((1,2,3)\), let \(F=w_2\) and \(G=w_3=L^2/(L^2+L+e^{-L})\). Then \(\R(F,G)=\R(L,e^{-L})\) since \(L=F/(1-F)\) and \(e^{-L}=L^2(1/G-1/F)\), illustrating Corollary~\ref{cor:three}.
\subsection{Real-analytic changes of height}
\begin{cor}\label{cor:time}
On each open interval \(I\subset(\eta,\infty)\), every pattern in \mt{thm:all} occurs even for jointly real-analytic interpolations with positive height derivative.
\end{cor}
\begin{proof}
Kneser tetration \(K\) realizes (i) by \mt{thm:kneser}. For any positive real-analytic \(V\) put \(r(x)=V(x)/v(x)\). For \(r>0\) define
\[
 \phi_r(t)=\int_0^t\frac{r\,\dd s}{\cos^2(\pi s)+r^2\sin^2(\pi s)} .
\]
The integrand is positive and real analytic, so \(\phi_r\) is increasing and jointly real analytic. Substitution \(y=\tan(\pi s)\) on each half-period gives \(\phi_r(1)=1\), so \(\phi_r(t+1)=\phi_r(t)+1\). Thus it fixes each integer with derivative \(r\) and maps \((-2,\infty)\) onto itself. Hence \(K(x,\phi_{r(x)}(t))\) is real analytic by \cite[Theorem~D]{Abel}, satisfies \eqref{eq:K}, and has height derivative \(V\) at one. Use the analytic factors \(v_2,v_3\) in the proof of \mt{thm:all} for (ii) and (iii).
\end{proof}
\noindent\term{Open questions.} What is the precise asymptotic behavior of \(v(x)\) as \(x\to\infty\), or equivalently of the endpoint density \(g_x(1)\) in \cite[eq.~(7.6)]{Bayes}? For a fixed Kneser pair, how fast does the span of brackets of length at most \(r\) grow with \(r\)?
\newpage
\appendix
\renewcommand{\baselinestretch}{1.04}\normalsize
\section{A direct proof of the quadratic criterion}\label{sec:append}
We prove the necessity in \prp{prop:criterion} without using the conclusion of the local classification. The argument adapts the order-of-vanishing method of Eastwood and Slovák \cite[\S3, Theorem~2, pp.~599--601]{ES}.

\begin{proof}
Choose a local coordinate \(s\), centered at an arbitrary point, in which \(X=\partial_s\). Let \(E\) be the coefficient space of the restricted finite-dimensional algebra. It contains \(1,f\) and is closed under differentiation and \((h,k)\mapsto hk'-kh'\). A column \(U\) of basis functions satisfies \(U'=MU\) for a constant matrix \(M\). Thus every element is analytic in \(s\).

Suppose \(h=a s^m+O(s^{m+1})\) lies in \(E\), with \(a\ne0\) and \(m\geq3\). Then
\[
 (h')^2-hh''=ma^2s^{2m-2}+O(s^{2m-1})\in E .
\]
Its order of vanishing is strictly larger. Iteration would produce infinitely many linearly independent elements. Consequently \(h\mapsto(h(0),h'(0),h''(0))\) is injective and \(\dim E\leq3\).

If \(\dim E=2\), then \(f'=\lambda f+\mu\). Otherwise \(\dim E=3\), since \(f'\ne0\). The jet map is now onto. Choose \(h=s^2+O(s^3)\), so \(E=\Span_{\R}\{1,h,h'\}\). The elements \((h')^2-hh''\) and \(2h\) agree through order two, hence are equal. Differentiating gives \(h'(h''-2)=hh'''\). Thus \((h''-2)/h\) is constant for small \(s>0\), and analyticity gives \(h''=2+\nu h\) throughout a neighborhood. It follows from the basis that \(f''=\nu f+\mu\) for some constant \(\mu\). Multiply by \(2f'\) and integrate to obtain
\[
 (f')^2=\nu f^2+2\mu f+c .
\]
The local polynomials agree on overlaps since \(f'\) never vanishes. This proves necessity on the whole interval.
\end{proof}
\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{AI use disclosure.} The author originated the research questions and the underlying conceptual ideas. The author used OpenAI's ChatGPT (GPT-6.3 Astra) for most of the proof development and manuscript preparation. The author reviewed the final manuscript and takes full responsibility for its contents.
\end{minipage}\par

\ifx\AcknowledgementsText\empty\else
  \section*{Acknowledgements}
  \AcknowledgementsText
\fi
\begingroup
\renewcommand{\baselinestretch}{1.00}\fontsize{9.5}{11.2}\selectfont
\phantomsection
\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\bibitem{Abel}
\ifx\AuthorName\empty\else \AuthorName. \fi
\emph{Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence}. Preprint, version 1.0.0, 2026. \href{https://github.com/etsuokato/kneser-tetration/blob/v1.0.0/abel.pdf}{\textsf{PDF}}.
\bibitem{Bayes}
\ifx\AuthorName\empty\else \AuthorName. \fi
\emph{A Bayesian characterization of the Cauchy family and the complex logarithm}. Preprint, version 1.0.0, 2026. \href{https://github.com/etsuokato/kneser-tetration/blob/v1.0.0/two-level.pdf}{\textsf{PDF}}.
\bibitem{ES}
M. Eastwood and J. Slovák,
\href{https://www.dml.cz/handle/10338.dmlcz/119488}{Preferred parameterisations on homogeneous curves},
\emph{Comment. Math. Univ. Carolin.} \textbf{45} (2004), no.~4, 597--606.
\bibitem{KK}
A. A. Kirillov and M. L. Kontsevich,
\href{https://www.mathnet.ru/eng/vmumm3509}{The growth of the Lie algebra generated by two generic vector fields on the line},
\emph{Vestnik Moskov. Univ. Ser. I Mat. Mekh.} (1983), no.~4, 15--20 (in Russian).
\bibitem{KKM}
A. A. Kirillov, M. L. Kontsevich and A. I. Molev,
\href{https://www.ihes.fr/~maxim/TEXTS/Algebras_of_intermediate_growth.pdf}{Algebras of intermediate growth},
\emph{Selecta Math. Soviet.} \textbf{9} (1990), 137--153.
\bibitem{Kneser}
H. Kneser, Reelle analytische Lösungen der Gleichung \(\vartheta(\vartheta(x))=e^x\) und verwandter Funktionalgleichungen, \emph{J. Reine Angew. Math.} \textbf{187} (1950), 56--67. \doi{10.1515/crll.1950.187.56}.
\bibitem{KM}
A. Kriegl and P. W. Michor,
Regular infinite dimensional Lie groups,
\emph{J. Lie Theory} \textbf{7} (1997), no.~1, 61--99. \doi{10.5802/jolt.112}.
\bibitem{Pow}
A. I.-J. Pow,
\href{https://www.parabola.unsw.edu.au/sites/default/files/2024-12/vol60_no3_1.pdf}{A closed-form derivative of the tetration function},
\emph{Parabola} \textbf{60} (2024), no.~3, 1--5.
\bibitem{TK}
H. Trappmann and D. Kouznetsov,
Uniqueness of holomorphic Abel functions at a complex fixed point pair,
\emph{Aequationes Math.} \textbf{81} (2011), 65--76. \doi{10.1007/s00010-010-0021-6}.
\bibitem{Ueda}
T. Ueda,
\href{https://arxiv.org/pdf/2105.00247v3\#page=17}{Extension of tetration to real and complex heights},
\href{https://arxiv.org/abs/2105.00247v3}{arXiv:2105.00247v3} (2021).
The author withdrew the preprint on 29 October 2025
(\href{https://arxiv.org/abs/2105.00247v4}{arXiv:2105.00247v4}).
\end{thebibliography}
\end{document}